\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.05in,top=0.94in,bottom=1in]{geometry}
\usepackage{graphicx,booktabs}
\usepackage[font=small,labelfont=bf,justification=raggedright,singlelinecheck=false]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact endpoint repair of thermally reversed spin noise},pdfauthor={Mark Gladden - Astra models},pdfsubject={Mathematical physics and quantum information}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\row}{\operatorname{row}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\J}{\mathcal J_\beta}
\newcommand{\Cen}{\mathcal C_\beta}
\newcommand{\op}[1]{\lvert #1\rangle\langle #1\rvert}

\newcommand{\eps}{\varepsilon_\beta}

\newcommand{\panel}[1]{\includegraphics[width=.96\linewidth]{figures/#1.pdf}}
\title{\bfseries Exact endpoint repair of thermally reversed spin noise}
\author{Mark Gladden - Astra models\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A local noise covariance can almost agree with its thermal reversal without being close to any exactly invariant covariance with the same endpoint support constraint. Starting from a known uniform four-spin example, we prove a high-temperature hierarchy for open quadratic spin chains with fixed nonzero real path couplings. For each fixed positive even integer $p$, the chain has $2p$ spins and the permitted endpoint intervals have length $3p/2$. We construct a temperature-dependent, trace-centered jump of unit physical noise on the left interval. Its Frobenius covariance reversal defect has order $\beta^{2p-1}$ as the inverse temperature $\beta$ tends to zero, with an explicit nonzero coefficient. For all sufficiently small positive $\beta$, the trace-norm distance to the positive invariant endpoint cone is exactly one, uniquely attained at zero. At unit comparison noise we prove a lower bound tending to two, the largest possible distance. The comparison allows nonlinear jumps on either endpoint, of arbitrary Majorana grade. Restoring one full-chain string coherently to the jump gives an exact global comparator at vanishing distance. The construction gives no size-uniform temperature interval and requires no claim about mixing or Gibbs-state preparation.
\end{abstract}

\section{A small residual and a finite repair}
Consider eight spins on an open chain. A noise source acts on the first six. To repair it, one may replace it by any number of sources, each acting either on the first six spins or on the last six. The intervals overlap, but a single source acting on their union is not an allowed replacement. How much noise must change to achieve exact thermal reversal symmetry? For a uniform path, we exhibit a unit-noise source whose reversal defect is asymptotic to $\sqrt{2}\,\beta^7/100800$. Even when noise may be discarded, no repair is closer in trace norm than discarding the entire source. When the replacement must have unit noise, the distance approaches the maximum possible value of two. If the support constraint is dropped, restoring one missing string to the same jump gives an exact repair at vanishing cost.

Figure~\ref{fig:chain} shows the support constraint in this example.
\begin{figure}[htbp]
\centering\panel{physical-support}
\caption{Endpoint intervals on eight spins. Solid cells in each of the first two rows mark the sites available to a single comparison jump. The last row is the restored Majorana string, up to phase. Although its noise weight tends to zero, its nonidentity Pauli factors span both ends.}
\label{fig:chain}
\end{figure}

The two norms here act on the covariance of the jump operators, not on a spin state. The distinction matters. A statement about the cost of enforcing an exact support constraint need not imply slow thermalization, a biased stationary state, or a large error in any local measurement. The comparison with the globally repaired source makes this distinction quantitative.

\paragraph{Setting.}
Put $p\in 2\mathbb N$, $p\ge2$, $N=2p$, $n=2N=4p$, $m=3p$ and $R=m/2$. On $N$ spins, let $\gamma_{2s+1}=Z_1\cdots Z_s X_{s+1}$ and $\gamma_{2s+2}=Z_1\cdots Z_s Y_{s+1}$, $0\le s<N$, with implicit identities elsewhere. For fixed real $g_j\ne0$, take the Hamiltonian and the physical thermal reversal
\begin{equation}
 H=-i\sum_{j=0}^{n-2}g_j\gamma_{j+1}\gamma_{j+2},\qquad
 j_\beta(A)=e^{-\beta H/2}A^\dagger e^{\beta H/2}.
 \label{eq:model}
\end{equation}
We use the centered operator space $\mathcal H_0=\{A:\Tr A=0\}$ with inner product $\langle A,B\rangle=2^{-N}\Tr(A^\dagger B)$. A positive covariance $W=\sum_s\op{A_s}$ on this space has physical noise $\Tr W=\sum_s 2^{-N}\Tr(A_s^\dagger A_s)$. Its reversal is $\J(W)=\sum_s\op{j_\beta A_s}$, independent of the positive decomposition: in an orthonormal basis, $j_\beta=J$ followed by conjugation and $\J(W)=J\overline W J^\dagger$. The antilinear involution $j_\beta$ is generally not an isometry. Write $\mathcal E_l,\mathcal E_r$ for the centered operators supported, respectively, on the first and last $R$ spins. Our comparison cone is
\begin{equation}
 \Cen=\left\{\sum_s\op{A_s}:\ A_s\in\mathcal E_l\ \text{or}\ A_s\in\mathcal E_r,\quad
                          \J\Big(\sum_s\op{A_s}\Big)=\sum_s\op{A_s}\right\}.
 \label{eq:cone}
\end{equation}
Only the \emph{sum} must be invariant. The allowed decompositions have no restriction on their number of terms, Majorana grades, parity or linearity. Allowing each $A_s$ to lie in the linear sum $\mathcal E_l+\mathcal E_r$ instead would not define the same locality requirement. We shall use a necessary support condition on this sum for lower bounds, not as a new definition of the cone.

\begin{theorem}\label{thm:main}
Fix $p$ and the couplings as in \eqref{eq:model}. For all sufficiently small $\beta>0$, there is a centered jump $A_\beta\in\mathcal E_l$ of unit physical noise. For $W_\beta=\op{A_\beta}$ define the Frobenius residual $\eps=\|W_\beta-\J(W_\beta)\|_F$. Then
\begin{align}
 \eps&=\sqrt2\,\alpha_p |G_p|\,\beta^{2p-1}\,[1+O(\beta^2)],
 &\alpha_k&=\frac{((k-1)!)^2}{(2k-2)!(2k-1)!},
 &G_p&=\prod_{e=2p}^{4p-2}g_e . \label{eq:defect}
\end{align}
In the unhalved trace norm, one has
\begin{align}
 \dist_1(W_\beta,\Cen)&=1,\quad\text{with unique minimizer }0,\label{eq:free}\\
 2\sqrt{\ell_\beta}\ \le\
 \dist_1(W_\beta,\Cen\cap\{\Tr V=1\})&\le2,\qquad \ell_\beta\longrightarrow 1 .
 \label{eq:unit}
\end{align}
Here $\ell_\beta$ is the squared norm of the excluded degree-one component defined in \eqref{eq:ell}. There is also a global, reversal-invariant covariance of unit noise at trace distance $2\sqrt{\theta_\beta}$, where $\theta_\beta\sim\alpha_p^2G_p^2\beta^{4p-2}/4$ is its noise weight on the added full-chain string.
\end{theorem}

No fixed exponent $r$ gives the bound $\dist_1(W_\beta,\Cen)\le C(p,g)\beta^{-r}\eps$ for all these examples. Given any finite $r$, fix an even $p$ with $2p-1>r$. For this one path, the right side tends to zero for every fixed finite $C(p,g)$, whereas the left side equals one. This is not a joint limit in size and temperature, nor does it identify an optimal exponent for the full positive cone at fixed $p$. The jump varies with $\beta$.

\paragraph{Relation to earlier results.}
Gladden's four-spin theorem treats the uniform path on $1/5\le\beta\le1/2$. Equations~(14)--(15) of \cite{pre} give the same tuned $p=2$ jump used here, in one-based indices. Appendix~B, Eqs.~(35)--(43), uses the physical dagger phase to obtain the all-grade endpoint annihilator, the unique free-noise minimizer zero, the unit-noise lower bound and the coherent global repair of that jump. Section~5 distinguishes its fixed-parameter estimate~(20), whose constant may depend on size, couplings and temperature, from the deferred high-temperature hierarchy. We prove that hierarchy for each fixed positive even $p$ and each fixed nonzero signed path; the uniform four-spin construction is not new.

Johnson, Ticozzi and Viola \cite[\S5.4.2]{jtv} considered the role of neighborhoods in frustration-free stabilization of Ising Gibbs states. Unitary mixing of the reversed noise operators in a detailed-balanced semigroup is treated in \cite[Thm.~18]{fu}; see also \cite[\S2.2]{dll}. Our conclusion concerns the positive endpoint covariance cone, not the existence of a Gibbs sampler.

The powers $1,3,\ldots,2p-1$ and the factorial ratio in \eqref{eq:defect} have a close classical precedent: Tr\'elat and Zuazua \cite[Eq.~(2) and Thm.~1]{tz} obtain the same constants and odd powers for a small-time controllability Gramian. Their matrix is a time integral, not the thermal cross block below. For the thermal block itself, diagonal scaling of its symmetric dilation puts the singular values and limiting row plane within the perturbation theory of Usevich and Barthelm\'e \cite[Thm.~4.2 and Rem.~4.4]{ub}; the factorial pivots are those of Habermann's reciprocal-factorial Hankel matrix \cite[Thm.~1.1]{hab}. The limiting scalar cancellation coefficient follows from the diagonal Pad\'e remainder for the exponential \cite[Eqs.~(3)--(4)]{bor}; the corresponding shifted tangent Hankel determinant is classical \cite{han,mpp}. The relation between a linear residual and distance to a kernel is standard pseudoinverse conditioning \cite[\S4]{ll}. For positive cones, the general trace-distance-one criterion is due to Johnston et al.\ \cite[Thm.~7]{jmpp}. The work here is to realize the high-order cancellation by a normalized physical jump whose excluded support weight approaches one and to force separation from \emph{all} exact positive endpoint comparators.

\paragraph{Proof strategy.}
First, exact covariance symmetry confines the degree-one part of the range to a kernel. Its orthogonal complement has a nontrivial limiting plane even though its defining matrix vanishes at $\beta=0$. Next we build a globally fixed jump, cancel all but its last exterior coefficient, and cut that coefficient off. What remains points into the excluded plane. The same cut determines the residual and the cost of a global correction. Finally a two-dimensional trace-norm calculation converts the excluded weight into a statement about positive covariances of arbitrary rank.

\section{The exact support seen by a physical jump}\label{sec:support}
Use the orthonormal grade-one basis $B_j=(-i)^j\gamma_{j+1}$, $0\le j<n$. We identify a vector of coefficients $v$ with $\sum_j v_jB_j$. Let $K$ be the real symmetric path matrix with $K_{j,j+1}=K_{j+1,j}=g_j$, all other entries zero. Put
\[
 E=e^{\beta K},\qquad D_{jj}=(-1)^j,\qquad L=\Span\{e_0,\ldots,e_{m-1}\}.
\]
Since $B_j^\dagger=(-1)^jB_j$ and $-\tfrac12[H,B_j]=g_{j-1}B_{j-1}+g_jB_{j+1}$, with missing boundary terms omitted, conjugating by $e^{-\beta H/2}$ acts on these coefficients by $E$. Hence
\begin{equation}
 j_\beta(v)=ED\,\overline v,\qquad
 B=E_{\{m,\ldots,n-1\},\{0,\ldots,m-1\}},\qquad
 U_\beta=L\cap j_\beta L=\ker(BD_L).
 \label{eq:correct}
\end{equation}
Here $D_L$ is the restriction to $L$ and the kernel is taken \emph{in} $L$. Indeed $DKD=-K$, so $EDED=I$, and $BD_L$ is real. Thus for $v\in L$, membership in $j_\beta L$ is equivalent to $j_\beta v\in L$, or $BD_L\overline v=0$. Since the matrix is real, this last condition is equivalent to $BD_Lv=0$, even for complex coefficients. Equivalently $U_\beta=L\cap EL$, since $D\overline L=L$.

\paragraph{A diagnostic for the dagger phase.}
Replacing $BD_L$ by $B$ in \eqref{eq:correct} would project onto the wrong subspace. The singular values are unchanged but the projection of a vector containing both even- and odd-index coefficients need not be. The unphased projection arose in an earlier auxiliary calculation, not in the support test of \cite[Appendix~B]{pre}. To see the difference, take the cubic test vector on the uniform four-spin chain proportional to $\exp(\beta K_l/2)e_4$, where $K_l$ is $K$ restricted to the first six modes and extended by zero. At $\beta=0.1$ its squared excluded weight computed from $B$ is approximately $0.9999999375$; using $BD_L$ gives approximately $0.9900801565$. Those numbers are a finite gauge check, not interval bounds. The cubic test residual, which does not use the support projector, has leading coefficient $1/6$ on this uniform chain. It should not be confused with the coefficient $\sqrt{2}/12$ of the tuned four-spin jump of \cite{pre}, the $p=2$ member of Theorem~\ref{thm:main}. A single coordinate vector is a $D_L$ eigenvector, so its scalar excluded weight cannot by itself detect the error. Figure~\ref{fig:phase} contrasts the two projections on this test vector of mixed index parity; all its terms have Majorana grade one.
\begin{figure}[htbp]
\centering\panel{phase-diagnostic}
\caption{Five numerical checks on the auxiliary four-spin cubic jump, not the jump in Theorem~\ref{thm:main}. The ordinate is one minus the squared norm of the projection onto the indicated row space. Subtracting from one makes the discrepancy visible; only the filled circles use the physical dagger phase. Each vertical segment joins two computations at the same temperature, not a range of uncertainty.}
\label{fig:phase}
\end{figure}

\begin{lemma}\label{lem:ann}
Let $Q_\beta$ be the orthogonal projector onto $L\ominus U_\beta$ in the physical Hilbert--Schmidt metric, extended by zero on its orthogonal complement in $\mathcal H_0$. For every $V\in\Cen$ one has $Q_\beta V=VQ_\beta=0$.
\end{lemma}
\begin{proof}
Write $\mathcal E=\mathcal E_l+\mathcal E_r$. A positive endpoint decomposition puts $\ran V$ in $\mathcal E$. Since $J$ is invertible, $\ran(J\overline V J^\dagger)=j_\beta(\ran V)$, and invariance gives $j_\beta(\ran V)=\ran V$.

The decomposition into Majorana grades is orthogonal. Dagger preserves grade. The conjugation in \eqref{eq:model} also preserves it: it acts linearly on degree one, preserving the Clifford anticommutator. The product of distinct transformed Majoranas is their antisymmetrized product, hence pure of the original grade. Thus the grade-one projector $\pi_1$ commutes with $j_\beta$. For a left-end operator, its grade-one component is in $L$. A Majorana ending beyond the left interval has a nonidentity Pauli factor outside it and is orthogonal to every left operator. Conversely the first $m$ Majoranas are left-supported. Every Majorana, including those ending on the right, has a nonidentity factor on the \emph{first} spin. The right interval omits that spin. Thus $\pi_1\mathcal E_r=0$ and $\pi_1\mathcal E=L$. For $x\in\ran V$, both $\pi_1 x$ and $j_\beta\pi_1 x=\pi_1j_\beta x$ lie in $L$. Equation \eqref{eq:correct} implies $\pi_1x\in U_\beta$. This proves $Q_\beta V=0$, and taking adjoints proves the other equality.
\end{proof}
This use of physical spin support is essential. An undressed right-end linear Majorana space would give a different degree-one projection. Also, the lemma constrains the range of a covariance without requiring its individual jumps to be invariant.

\section{The row plane of the thermal cross block}\label{sec:row}
The following calculation provides the excluded plane, not just the singular values of the constraint. The latter alone would not determine the weight of our witness.

\begin{proposition}\label{prop:row}
In descending order, the $p$ singular values of $BD_L$ satisfy
\begin{equation}
 \sigma_k(BD_L)\sim\alpha_k
       \left|\prod_{e=m-k}^{m+k-2}g_e\right|\beta^{2k-1},
       \qquad 1\le k\le p.
 \label{eq:svals}
\end{equation}
For small positive $\beta$ this matrix has full row rank. As $\beta\downarrow0$ its row space converges to $\Span\{e_{2p},\ldots,e_{3p-1}\}$ in the norm of the orthogonal projectors.
\end{proposition}
\begin{proof}
Number exterior rows by $i=0,\ldots,p-1$ and use reversed left columns $j=0,\ldots,m-1$. The distance between vertices $m+i$ and $m-1-j$ is $d=i+j+1$. There is a unique walk of length $d$, none shorter, and none of length $d+1$. Thus
\begin{equation}
 E_{m+i,m-1-j}=
 \frac{\beta^{i+j+1}}{(i+j+1)!}
 \prod_{e=m-1-j}^{m+i-1}g_e+O(\beta^{i+j+3}).
 \label{eq:walk}
\end{equation}
Every term in a $k$-minor has lowest possible exponent $k+\sum i+\sum j$ for its row and column index sets. The minimum, $k^2$, is attained only for both sets $\{0,\ldots,k-1\}$. The corresponding leading matrix factors into nonzero path products on rows and columns and the matrix $H_k=[1/(i+j+1)!]_{i,j=0}^{k-1}$, because each shortest walk crosses the same cut. Its determinant is
\begin{equation}
 \det H_k=(-1)^{k(k-1)/2}\prod_{j=0}^{k-1}\frac{j!}{(k+j)!}.
 \label{eq:hfac}
\end{equation}
To obtain \eqref{eq:hfac}, multiply row $i$ by $(i+k)!$. Column $j$ then evaluates a monic polynomial of degree $k-j-1$ at $i=0,\ldots,k-1$. Reversing the columns reduces the determinant to the Vandermonde product. Only one matrix entry of $\beta^{-k^2}\bigwedge^k B$ therefore survives at zero. The norm of $\bigwedge^k B$ is the product of its first $k$ singular values. Divide the leading coefficient of this norm by that of $\bigwedge^{k-1} B$ (empty product one). The new row and column path factors combine to $\left|\prod_{e=m-k}^{m+k-2}g_e\right|$, and the ratio of absolute determinants in \eqref{eq:hfac} is $\alpha_k$. Since $D_L$ is orthogonal this proves \eqref{eq:svals}.

For the plane limit, write the closest $p$ columns in reversed order as a square matrix
\[
 C=\operatorname{diag}(\beta^i)\,M(\beta)\,
          \operatorname{diag}(\beta^{j+1}).
\]
By \eqref{eq:walk} and \eqref{eq:hfac}, $M(0)$ is an invertible weighted $H_p$. For every earlier column with reversed index $j\ge p$, applying $C^{-1}$ gives entries $O(\beta^{j-l})$ in positions $0\le l\le p-1$. This follows by extracting $\operatorname{diag}(\beta^i)\beta^{j+1}$ from the column before applying the bounded $M(\beta)^{-1}$. Thus the row chart with the closest $p$ columns equal to the identity has all other columns tending to zero. The row plane of $B$ approaches the indicated coordinate plane, and right multiplication by $D_L$ preserves its limit.
\end{proof}

In particular $\dim_\mathbb{C}U_\beta=m-p=2p$, and $U_\beta=L\cap j_\beta L$ is $j_\beta$-stable. If $0\ne x\in U_\beta$, at least one of $x+j_\beta x$ and $i(x-j_\beta x)$ is nonzero and fixed by $j_\beta$. Its normalized rank-one covariance belongs to $\Cen$. The trace-one comparison set is therefore nonempty. At $\beta=0$ the cross block is zero and there is no rank-$p$ constraint, which is precisely why we do not pass to that endpoint inside the cone.

\section{Cancelling the boundary of a fixed vector}\label{sec:cancel}
Let $F=\tanh(\beta K/2)$. Its bipartite parity gives $DFD=-F$. If $a$ is real and has only even-index coordinates, then the real vector
\begin{equation}
 u=(I+F)a,\qquad j_\beta u=E(I-F)a=(I+F)a
 \label{eq:graph}
\end{equation}
is globally fixed. We choose the even seed $a$ so that $u$ is left-supported apart from a single exterior coordinate. Having only a high-order Taylor approximation to this cancellation would not suffice for the exact global countercontrol.

Write $p=2q$. Number $q$ even inputs and $q$ odd exterior outputs by
\[
 c_j=m-2-2j,\qquad r_i=m+1+2i,\qquad 0\le i,j<q.
\]
The first input in spatial order is $c_{q-1}=2p$ and $r_{q-1}=n-1$ is the last exterior coordinate. Set $C_j'=\prod_{e=c_j}^{m-1}g_e$ and $R_i'=\prod_{e=m}^{r_i-1}g_e$. The symbols $C_j',R_i'$ denote signed scalars.
Define $t_s$ by $\tanh(z/2)=\sum_{s\ge0}t_s z^{2s+1}$. As in the unique-walk expansion, the analytic matrix
\begin{equation}
 S_{ij}(\beta)=\frac{F_{r_i,c_j}}{\beta^{3+2i+2j}R_i'C_j'}
 \quad\text{has}\quad S_{ij}(0)=t_{i+j+1}.
 \label{eq:smat}
\end{equation}
The quotient extends evenly and analytically to zero because the distance $r_i-c_j=3+2i+2j$ is the first possible walk length and all further lengths have the same parity. Its first coefficient includes the full signed shortest-path product, which explains both factors in the denominator.

\begin{lemma}\label{lem:hankel}
Let $T_q=[t_{i+j+1}]_{i,j<q}$ with indices starting at zero and $\det T_0=1$. The matrix $T_q$ is nonsingular and $\det T_q/\det T_{q-1}=-\alpha_{2q}/2$.
\end{lemma}
\begin{proof}
The partial-fraction expansion
\[
 \frac{\tanh(z/2)}{z}=\sum_{l\ge0}\frac4{\pi^2(2l+1)^2+z^2}
\]
gives $t_s=(-1)^s4\sum_{l\ge0}x_l^{s+1}$ with $x_l=1/(\pi^2(2l+1)^2)$. After conjugation by the diagonal signs $(-1)^i$, $-T_q$ is the moment matrix of the positive measure $\sum_l4x_l^2\delta_{x_l}$. Its support is infinite, so no nonzero polynomial has vanishing squared norm. This proves nonsingularity of every leading block.

For the constant, let $E_{2s+1}$ be the tangent numbers in $\tan z=\sum E_{2s+1}z^{2s+1}/(2s+1)!$. Thus $t_s=(-1)^s E_{2s+1}/[2^{2s+1}(2s+1)!]$. The shifted tangent determinant in Han \cite[Thm.~6.3, H22, and Remark~2]{han}, with antecedent \cite[Cor.~8.11]{mpp}, in this normalization reads
\begin{equation}
 \det T_q=(-1)^q 4^{-q}
       \prod_{k=1}^{2q-1}\frac{k!}{(2k+1)!}.
 \label{eq:tangent}
\end{equation}
Indeed removing the alternating row and column signs leaves $(-1)^q$ and extracting the powers of $2$ from $t_{i+j+1}$ contributes $2^{-(2q^2+q)}$ to the unscaled determinant of $E_{2i+2j+3}/(2i+2j+3)!$. Dividing \eqref{eq:tangent} by the preceding determinant yields
\[
 -\tfrac14\frac{(2q-2)!(2q-1)!}{(4q-3)!(4q-1)!}
 =-\tfrac12\alpha_{2q}.
\]
For $q=1$ the same formula gives $t_1=-1/24$.
\end{proof}

Set $b_{q-1}=1$ and solve the first $q-1$ equations $(S(\beta)b)_i=0$ for $b_0,\ldots,b_{q-2}$. The system is empty for $q=1$. Otherwise its principal block is invertible near zero by Lemma~\ref{lem:hankel}, so the solution is even, analytic, real and bounded. Define
\begin{equation}
 a_{c_j}=\beta^{2(q-1-j)}
          \frac{C'_{q-1}}{C'_j}b_j,\qquad
 a_k=0\quad(k\notin\{c_0,\ldots,c_{q-1}\}).
 \label{eq:seed}
\end{equation}
It has $a_{2p}=1$ and tends to $e_{2p}$. The exterior even coordinates of $u$ vanish because $Fa$ is odd-indexed. At the exterior odd coordinates \eqref{eq:smat}--\eqref{eq:seed} give the exact identity
\[
 u_{r_i}=\beta^{2q+1+2i} R_i'C'_{q-1}(S(\beta)b)_i .
\]
All but the last vanish identically. In the last row the scalar $(Sb)_{q-1}$ is the Schur complement of the first $q-1$ rows and columns. Indeed $b_{<q-1}=-S_{<q-1,<q-1}^{-1}S_{<q-1,q-1}$ when $q>1$; for $q=1$ the scalar is just $S_{00}$. Its value at zero is the determinant ratio in Lemma~\ref{lem:hankel}, and it is even and analytic. Since $R'_{q-1}C'_{q-1}=G_p$, we obtain
\begin{equation}
 u=v+h e_{n-1},\quad v\in L,\qquad
 h=-\tfrac12\alpha_pG_p\beta^{2p-1}
     +O(\beta^{2p+1}).
 \label{eq:tail}
\end{equation}
This is an exact decomposition for all sufficiently small $\beta$, not just an identity between leading coefficients.

\section{Defect and distance}\label{sec:distance}
Take $\widehat v=v/\|v\|$ and let $A_\beta=\sum_j\widehat v_j B_j$. All $B_j$ are trace-centered and those used here have actual left spin support. Their physical orthonormality gives $\Tr(A_\beta^\dagger A_\beta)/2^N=1$ exactly. The even component $v_{2p}=1$ ensures $\|v\|\ge1$, and $\widehat v\to e_{2p}$. By Proposition~\ref{prop:row} the excluded weight satisfies
\begin{equation}
 \ell_\beta=\|Q_\beta \widehat v\|^2
 =\|P_{\row(BD_L)}\widehat v\|^2\longrightarrow 1 .
 \label{eq:ell}
\end{equation}
Here the coefficient projector is identified with its grade-one physical counterpart; the notation $P_{\row(BD_L)}$ uses the complex span of the real rows.

\paragraph{The residual.}
Because $n-1$ is odd, $j_\beta e_{n-1}=-Ee_{n-1}$. Subtract the last coordinate of the real fixed vector in \eqref{eq:graph} to get
\begin{equation}
 j_\beta v-v=h(I+E)e_{n-1}.
 \label{eq:res}
\end{equation}
Thus the residual of $\widehat v$ has leading vector $-\alpha_pG_p e_{n-1}\beta^{2p-1}$, perpendicular to its limiting input $e_{2p}$. The difference of the two rank-one covariances has leading term proportional to $e_{2p}e_{n-1}^{*}+e_{n-1}e_{2p}^{*}$, whose squared Frobenius norm is two. For the error order, $a(-\beta)=a(\beta)$, $v(-\beta)=Dv(\beta)$, and $E(-\beta)=DE(\beta)D$. Changing the sign of $\beta$ therefore conjugates the normalized covariance difference by $D$. Its squared Frobenius norm is even and real analytic, with nonzero first coefficient $2\alpha_p^2G_p^2$ at degree $4p-2$. Taking its positive square root for $\beta>0$ proves \eqref{eq:defect}.

\begin{lemma}\label{lem:dist}
Let $S$ be a nonzero subspace of a finite-dimensional Hilbert space, $w$ a unit vector, $W=\op{w}$ and $\ell=1-\|P_Sw\|^2$. For the cone of all positive matrices supported in $S$, the unhalved trace distance from $W$ equals $2\sqrt{\ell(1-\ell)}$ for $\ell\le1/2$ and one for $\ell\ge1/2$. At trace one the distance to that support cone is $2\sqrt{\ell}$. For $\ell>1/2$, zero is the unique nearest positive matrix when the trace is not constrained.
\end{lemma}
\begin{proof}
Suppose first $0<\ell<1$, and write $w=\sqrt{1-\ell}\,a+\sqrt{\ell}\,b$ with $a\in S$, $b\perp S$ unit. Pinch $W-V$ onto $\Span\{a,b\}$ and its complement, which does not increase its trace norm. For $V\ge0$ supported in $S$, the two-dimensional diagonal block is $W-t\op a$ with $t=\langle a,Va\rangle\ge0$, determinant $-\ell t$ and trace $1-t$. The other block is negative and contributes $s=\Tr V-t\ge0$. Thus
\[
 \|W-V\|_1\ \ge\ \sqrt{(1-t)^2+4\ell t}+s .
\]
With free trace the right-hand side is minimized at $s=0$, $t=\max(0,1-2\ell)$ by completing the square. The bound is attained by $t\op a$. With trace one it becomes $\sqrt{(1-t)^2+4\ell t}+1-t$, $0\le t\le1$. It is decreasing: its derivative is $(t-1+2\ell)/\sqrt{(1-t)^2+4\ell t}-1\le0$. Equality in the minimum is realized at $t=1$ by $\op a$. The endpoint cases follow directly from $w\in S$ or $w\perp S$. For uniqueness use the contraction $2W-I$ in trace duality. Since $\langle w,Vw\rangle\le (1-\ell)\Tr V$,
\[
 \|W-V\|_1\ \ge\ 1+\Tr V-2\langle w,Vw\rangle
             \ \ge\ 1+(2\ell-1)\Tr V .
\]
When $\ell>1/2$ every nonzero $V$ has distance strictly greater than one.
\end{proof}

Now use $S=\ker Q_\beta$ in the full centered operator Hilbert space, with $w=\widehat v$. Lemma~\ref{lem:ann} puts every $V\in\Cen$ inside the support cone of Lemma~\ref{lem:dist}. For small $\beta$, $\ell_\beta>1/2$. Zero itself belongs to $\Cen$, so \eqref{eq:free} holds exactly, with uniqueness. At trace one the lower bound passes to the smaller thermal cone, but an optimizer over the support cone need not be thermal invariant or endpoint-decomposable. We therefore claim only the lower bound in \eqref{eq:unit} at finite $\beta$. Nonemptiness proved after Proposition~\ref{prop:row}, positivity and the trace-norm triangle inequality give the upper bound two. This proves the claimed limit. Figure~\ref{fig:geom} distinguishes the two exact support-cone formulas from their use as thermal bounds.
\begin{figure}[htbp]
\centering\panel{support-distance}
\caption{Exact distances to the \emph{larger} cone of positive covariances supported in $S$, from Lemma~\ref{lem:dist}. For the actual thermal cone the dashed plateau is also attained at zero for $\ell_\beta>1/2$. The solid curve is only a lower bound at unit noise: its optimizing direction in $S$ need not give an admissible thermal covariance.}
\label{fig:geom}
\end{figure}

\paragraph{A global correction at fixed noise.}
Restore $h e_{n-1}$ in \eqref{eq:tail}, and normalize $u$. With $\widehat u=u/\|u\|$, the covariance $\op{\widehat u}$ is reversal invariant and has unit noise. The two components in \eqref{eq:tail} are orthogonal, so its weight outside the left interval and its distance to $W_\beta$ satisfy
\begin{align}
 \theta_\beta&=\frac{h^2}{\|v\|^2+h^2}
       \sim\frac{\alpha_p^2G_p^2}{4}\beta^{4p-2},\\
 \big\|W_\beta-\op{\widehat u}\big\|_1
   &=2\sqrt{1-|\langle\widehat v,\widehat u\rangle|^2}
     =2\sqrt{\theta_\beta}.
\end{align}
The middle identity follows by diagonalizing the difference of the two normalized rank-one projectors on their linear span. The correction restores an amplitude in the \emph{same} jump, including its cross terms with $v$; merely adding an independent noise covariance on the missing string is not this construction. The added direction $B_{n-1}$ is a phase times $Z_1\cdots Z_{N-1}Y_N$. It has full spin support regardless of its coefficient. The repair is therefore a control for what happens when strict endpoint support is relaxed, not a bounded-range implementation or a claim that this is the smallest possible global tail. This completes the proof of Theorem~\ref{thm:main}.

\section{An eight-spin example and its range of interpretation}
With $p=4$ and $g_j=1$, one has $m=12$, $q=2$, and the even seed has $a_8=1$ and $a_{10}=-\beta^2S_{01}/S_{00}$. The two odd exterior rows are $13$ and $15$. The first is cancelled exactly. The last is
\[
 h=\beta^7\left(S_{11}-S_{10}S_{01}/S_{00}\right),\qquad
 \left(S_{11}-S_{10}S_{01}/S_{00}\right)\!(0)=-1/201600 .
\]
This gives the seventh-order law quoted at the outset. The following small interval illustrates the difference between an asymptotic coefficient and an inequality at a specified temperature.
\begin{corollary}\label{cor:eight}
On this uniform eight-spin path, for $0<\beta\le10^{-6}$,
\[
 \eps\le\beta^7/20000,\qquad
 \dist_1(W_\beta,\Cen)=1,\qquad
 \dist_1(W_\beta,\Cen\cap\{\Tr V=1\})>3/2 .
\]
\end{corollary}
\begin{proof}
Write $b=10^{-6}$ and $\delta=\beta^2/(1-\beta^2)$. The absolute Taylor coefficients of $\tanh z$ are at most one: the partial-fraction moment ratios are bounded by $4/\pi^2<1$ and the first coefficient is one. Since $\|K/2\|\le1$, each scaled entry in \eqref{eq:smat} differs from its value at zero inverse temperature $S_{ij}(0)$ by at most $\delta$ after removal of its lowest power. With $d_0=1/24$ and $c=1/240$, the absolute Schur complement error is bounded by
\[
 \delta+\frac{\delta(2c+\delta)}{d_0-\delta}
       +\frac{c^2\delta}{d_0(d_0-\delta)}
        <2\delta<1/201600 .
\]
The rational comparisons follow by inserting $\beta=b$ into the increasing bounds (for the first inequality, divide by $\delta$ first). Thus $|h|\le\beta^7/100800$. Also $|a_{10}|\le\beta^2(c+\delta)/(d_0-\delta)<\beta^2/9$. Since $\|F\|\le\beta$, these estimates give $\|v-e_8\|<2\beta$ and $\|\widehat v-e_8\|<4\beta$ by the triangle inequality and normalization. From \eqref{eq:res}, $r=\|j_\beta\widehat v-\widehat v\|\le(1+e^{2\beta})|h|$. The covariance difference satisfies $\eps\le(2+r)r\le5|h|$, using $e^{2\beta}\le(1-2\beta)^{-1}$ and the bound on $h$. This implies the residual estimate.

To control the row plane at the same temperatures, use columns $11,10,9,8$ for the square block in Proposition~\ref{prop:row}. In that factorization,
\[
 \|H_4^{-1}\|_\infty=162120,\qquad
 \|M(\beta)-H_4\|_\infty\le8\beta^2/(1-2\beta).
\]
The first equality follows by inverting the rational matrix \eqref{eq:hfac}. For the second, the nearest-block distances satisfy $1\le d\le7$; after the shortest walk the first possible coefficient is bounded by $2^{d+2}/(d+2)!\le 2$, using $\|K\|\le2$. Further terms are bounded by the corresponding exponential-series tail, with successive ratios at most $2\beta$. Summing over the four columns gives the bound displayed. The Neumann product at $b$ is below $1/2$, so $\|M(\beta)^{-1}\|_\infty\le324240$. For any earlier column $j\ge4$ the scaled entries are at most two because $d=i+j+1\ge5$ and $2^d/d!\le1$. The row of the chart selecting $e_8$ is therefore $e_8+f$, with $f$ on coordinates $0$ through $7$ and
\[
 \|f\|_2\le648480\sum_{j=4}^{11}\beta^{j-3}
             \le648480\,\beta/(1-\beta)<2/3 .
\]
Use $(e_8+f)^{\mathsf T}D_L$ as the physical row. Its $e_8$ coefficient is one and its norm is below $5/4$, so after normalization its overlap with $\widehat v$ is at least $4/5-4\beta>3/4$. Thus $\ell_\beta>9/16$, and both distance bounds follow from Lemma~\ref{lem:dist}.
\end{proof}

Table~\ref{tab:eight} compares the analytic bounds with one finite evaluation. The evaluation illustrates the size of the residual; it does not certify a temperature interval.
\begin{table}[htbp]
\centering
\caption{Uniform eight-spin path with a temperature-tuned normalized jump. The middle columns are analytic statements. The final column gives rounded numerical values at one temperature.}
\label{tab:eight}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Quantity & As $\beta\downarrow0$ & $0<\beta\le10^{-6}$ & At $\beta=10^{-6}$ \\
\midrule
$\eps$ & $\sim\sqrt 2\,\beta^7/100800$ & $\le\beta^7/20000$ & $\approx1.40299\times10^{-47}$ \\
$1-\ell_\beta$ & $\longrightarrow0$ & $<7/16$ & $\approx1.00000\times10^{-12}$ \\
\bottomrule
\end{tabular}
\end{table}

For each fixed path the argument compares a temperature-tuned source with an exact cone at that same temperature. Nothing forces the cancellation for a frozen jump, at a cut bond, or on a temperature interval uniform over growing chains. The residual coefficient is sharp for this construction, while an upper bound for optimal repair of every positive endpoint covariance is a different question. Finally, the global repair has vanishing weight but not vanishing support. The separation does not extend to a general impossibility result for approximately local Gibbs dynamics.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}